\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=27mm,bottom=25mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,xcolor,fancyhdr}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{182636}
\definecolor{teal}{HTML}{006660}
\definecolor{slate}{HTML}{526573}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdftitle={A Lean certificate for a finite range of Erdos problem 287},
  pdfsubject={A 5866-digit bound on the largest denominator},
  pdfauthor={Vasil Zakiev}}
\newcommand{\sect}[2]{\par{\sffamily\bfseries\color{teal}\large #1\quad #2\par}\vspace{2pt}}
\newcommand{\lead}[1]{\textbf{\color{teal}#1}\enspace}
\newcommand{\stat}[1]{\textbf{#1}\enspace}

\newcommand{\stopproof}{\hfill\(\square\)}
\newcommand{\refs}[3]{\par\noindent\hangindent=23pt\hangafter=1\makebox[23pt][l]{\textbf{\color{teal}[#1]}}#2\ \emph{#3}\par}
\ifdefined\bodyonly
\else
\fi
\begin{document}
\color{ink}
\raggedbottom
{\sffamily\bfseries\fontsize{24}{28}\selectfont
A Lean certificate for a finite range\\of Erd\H{o}s problem 287\par}
{\sffamily\color{slate}Vasil Zakiev\quad\textperiodcentered\quad Preprint v1\par}
\vspace{2pt}
\lead{Abstract.} Can distinct integers greater than one have reciprocals summing to one if every consecutive gap is at most two? We rule this out whenever the largest denominator is at most a specified 5,866-digit integer. The proof uses the prime-power construction of Wankang Chen [2, \S10]. A certificate of 15,584 overlapping intervals joins elementary small cases to the stated endpoint. Lean checks the primality witnesses and every interval join. The unrestricted problem remains open.

\sect{1}{The finite theorem}
Let \(1<n_1<\cdots<n_k\) be integers with \(k\ge2\), and put \(a=n_1\) and \(M=n_k\). Erd\H{o}s and Graham [1] ask whether the equation \(\sum_i 1/n_i=1\) forces a gap of at least three. The example \(1/2+1/3+1/6=1\) shows that three would be sharp.

\lead{Theorem.} If \(\sum_{i=1}^{k}1/n_i=1\) and
\[
 M\le B=\left\lfloor\frac{16\cdot 6825331289369^{457}}{3}\right\rfloor,
 \qquad 2^{19486}<B<2^{19487},
\]
then \(n_{i+1}-n_i\ge3\) for some \(1\le i<k\).

The formalization follows the statement in [3]. The endpoint is inclusive. A counterexample with \(M>B\) would lie outside the theorem, even if \(M\) also had 5,866 digits.

\sect{2}{Forcing two consecutive omissions}
\lead{Lemma 1.} Let \(t=q^r\le M\) with \(q\) prime and \(r\ge1\). Put \(h=\lfloor M/t\rfloor\) and \(D=\operatorname{lcm}(1,\ldots,h)\). If
\[
                 h<q\qquad\text{and}\qquad
                 \sum_{j=1}^{h}D/j<q,
\]
then no multiple of \(t\) can be selected as a denominator.

\stat{Proof.} Multiply the equation by \(tD\). Since \(M<qt\), every denominator has \(q\)-adic valuation at most \(r\). After cancellation all terms can be reduced modulo \(q\). If \(t\nmid n_i\), the numerator of \(tD/n_i\) is divisible by \(q\). A selected multiple \(jt\) contributes \(D/j\). The right side \(tD\) vanishes modulo \(q\). A nonempty sum of the positive weights \(D/j\) is strictly between zero and \(q\), a contradiction. \stopproof

\stat{Example.} For \(h=5\) the weights are \(60,30,20,15,12\), with sum \(137\). For \(h=1,2,3,4\) the corresponding sums are \(1,3,11,25\). This explains the threshold on the prime in the next lemma.

\stat{Why an interval is possible.} Fix \(t\). Until \(M\) reaches the next multiple of \(t\), the weights do not change. The same exclusion can therefore serve many values of \(M\). Pairing it with an exclusion at a neighboring integer gives a way to rule out an entire interval at once.

\newpage
\lead{Lemma 2.} Let \(q>137\) be prime and \(r\ge1\) an integer. Put \(t=q^r\). If \(P=2t+1\) is prime, the required gap exists for every maximum in the interval
\begin{equation}
              P\le M\le \left\lfloor\frac{16t}{3}\right\rfloor .
\end{equation}

\stat{Proof.} The upper endpoint gives \(M<6t\) and \(M<3P\). Lemma 1 applied to \(t\) excludes \(2t\), and applied to the prime \(P\) excludes \(2t+1\). It remains to check that this pair lies within the span of the denominators. Integration gives
\[
    1\le\sum_{m=a}^{M}\frac1m < \log\frac{M}{a-1}.
\]
Thus \(a-1<M/e<3M/8\). For any integer \(n\) with \(3M\le8n\) and \(n+1\le M\), we have \(a\le n<n+1\le M\). Two omissions here force a gap of at least three, or contradict the inclusion of an endpoint. Apply this observation to \(n=2t\). \stopproof

The interval (1) uses the rational lower bound \(8/3\) for \(e\). Chen's argument [2] gives the longer interval ending at \(\lfloor 2et\rfloor\). The shorter interval suffices for all the joins below.

\sect{3}{Small maxima and the first join}
We have \(M\ge3\). For \(M=3\), Lemma 1 with \(t=3\) excludes the maximum. For each row below, apply Lemma 1 to the two powers in the third column. They divide the two sites in the second column, respectively. The last column lists the largest \(h\) for each application.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{r@{\hspace{22pt}}r@{\hspace{22pt}}r@{\hspace{22pt}}r}
\hline
\(\boldsymbol{M}\) & \textbf{Sites} \(n,n+1\) & \textbf{Prime powers} & \textbf{Largest} \(h\)\\
\hline
4--5     & 3, 4     & 3, 4     & 1, 1\\
6--7     & 4, 5     & 4, 5     & 1, 1\\
8--15    & 7, 8     & 7, 8     & 2, 1\\
16--20   & 13, 14   & 13, 7    & 1, 2\\
21--31   & 16, 17   & 16, 17   & 1, 1\\
32--63   & 31, 32   & 31, 32   & 2, 1\\
64--154  & 61, 62   & 61, 31   & 2, 4\\
155--304 & 121, 122 & 121, 61  & 2, 4\\
305--738 & 277, 278 & 277, 139 & 2, 5\\
\hline
\end{tabular}
\end{center}
For every row \(n+1\le M\) and \(3M\le8n\). In the last row, for example, the weight sums are at most \(3\) and \(137\), strictly below \(277\) and \(139\). This proves the theorem through \(738\).

The first certificate row is \((q,r)=(281,1)\). Both \(281\) and \(563\) are prime and (1) gives \([563,1498]\). The overlap with the small cases covers the transition at \(739\).

\newpage
\sect{4}{Verifying the certificate}
Start at \(A=738\). For each row \((q,r)\), check \(q>137\), \(r\ge1\), primality of \(q\) and \(2q^r+1\), and the inequalities
\[
           2q^r\le A<\left\lfloor16q^r/3\right\rfloor .
\]
Then replace \(A\) by the right endpoint. By Lemma 2 this proves the claim at every previously uncovered integer through the new endpoint. There are \(3,491\) rows in the first table and \(12,093\) in the second. The last pair is \((6825331289369,457)\), giving exactly \(A=B\). Integer comparisons give \(10^{5865}\le B<10^{5866}\) and the two powers of two in the theorem. This completes the proof with the finite checks described below. \stopproof

\stat{Formal check.} The source release [5] contains the tables and the Lean proof. In \texttt{Lean/LocalGap.lean} the reciprocal sum is over the reals. The small cases and the implication for a single row are proved there. \texttt{RowPrimality.lean} checks recursive Lucas certificates for \(q\) and proves the primality test for \(P=2q^r+1\). The 974 blocks of 16 rows each are evaluated by kernel reduction. \texttt{Through19486.lean} joins the blocks. In \texttt{Lean/Erdos287.lean}, \texttt{finite287Exact} states the theorem with endpoint \(B\) and \texttt{finite287} gives its power-of-two corollary.

\stat{Arithmetic cross-check.} A separate Python program checks the same tables using trial division for \(q\). For \(P\), it verifies
\[
  2^{P-1}\equiv1\pmod P,\qquad
  \gcd(2^{(P-1)/q}-1,P)=1,\qquad q^{2r}>P .
\]
For each prime \(\ell\mid P\), the order of \(2\bmod\ell\) divides \(2q^r\) and does not divide \(2q^{r-1}\). Thus \(q^r\mid\ell-1\), so \(\ell>\sqrt P\). This proves primality. The formal theorem stands independently of this program.

\stat{Reproduction.} In [5], \texttt{VERIFICATION.md} gives the commands for Lean 4.33.1 with the pinned mathlib revision, and for the arithmetic replay. Each data line consists of an index, a prime \(q\) and an exponent \(r\). Read the dyadic table first, then \texttt{total-12092.txt}. The indices restart at zero in the second table. Only the primes, exponents and joins are needed for the proof.

\stat{Scope.} The contribution is the explicit finite certificate and its formal verification. The construction follows [2]. The separate Lean development [4] gives a 3,471-digit endpoint at the cited revision. No priority claim or assertion of infinitely many suitable prime pairs is needed.

\begingroup\small\setlength{\parskip}{3pt}
\lead{AI disclosure.} OpenAI Codex developed the mathematical arguments, generated witnesses and Lean proofs, ran the checks and drafted this text. There has been no external peer review.

{\sffamily\bfseries\color{teal}References and reproducibility\par}
\refs{1}{P. Erd\H{o}s and R. L. Graham (1980).}{Old and New Problems and Results in Combinatorial Number Theory, p.~33. \href{https://www.erdosproblems.com/287}{Problem 287}.}
\refs{2}{W. Chen.}{\href{https://github.com/Usernames686/erdos-287-asymptotic-preprint/blob/46a0a033aaa06c6cfdde90d54b02e5c3a2d116e2/effective_main/erdos287_effective_main.tex\#L3024-L3079}{An Effective Theorem for Erd\H{o}s Problem 287}, \S10, revision 46a0a03.}
\refs{3}{Formal Conjectures.}{\href{https://github.com/google-deepmind/formal-conjectures/blob/072572e53e08a232a06d93b08999e79c6414cb0e/FormalConjectures/ErdosProblems/287.lean}{Statement of Erd\H{o}s problem 287}, revision 072572e.}
\refs{4}{M. Tobi.}{\href{https://github.com/mmayasaurus/erdos-287-lean/blob/886342afdce863a87ff036d50fd486afb1b1985d/experiments/W1181.lean}{Erd\H{o}s problem 287, Lean window W1181}, revision 886342a.}
\refs{5}{V. Zakiev.}{\href{https://github.com/wargoblin/erdos-287-lean/tree/v1.0.0}{Certificate, Lean sources and reproduction instructions}, v1.0.0.}
\endgroup
\end{document}